\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=25mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,mathtools,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\hypersetup{pdftitle={Simultaneous cycle weights and simple central zeros of Artin L-functions},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathbb H}

\newcommand{\A}{\mathbb A}
\newcommand{\FF}{\mathbb F}
\newcommand{\kk}{\mathbb D}
\newcommand{\cC}{\mathcal C}
\newcommand{\cO}{\mathcal O}
\newcommand{\fa}{\mathfrak a}
\newcommand{\fb}{\mathfrak b}
\newcommand{\fh}{\mathfrak h}
\newcommand{\fp}{\mathfrak p}

\newcommand{\Nm}{\mathrm N}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\supp}{supp}

\newcommand{\rtr}{\operatorname{Re}\tr}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Simultaneous cycle weights and simple central zeros of Artin \textit{L}-functions\par}
\vspace{3pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 2 January 2027
\end{center}

\noindent\textbf{Abstract.}
We answer the question of He and Jian on simultaneous cycle weights at prescribed edge energies in synthetic arithmetic cohomology.
Over all finite levels, the exact range is the image of a product of spheres in quaternionic matrix spaces. The dimensions depend only on the graph. At a specified level we give a finite criterion in terms of multiplicities of Artin zeros.
Even with all energies one and all cycle weights in $\{0,2,-2\}$, graphs can force a simple central zero of a symplectic representation of arbitrarily large dimension.
We supply these zeros by constructing, for every $d\ge1$, at least $c_d X^{1/2}$ inequivalent irreducible symplectic monomial Artin representations of degree $4d$ and conductor at most $X$ with a simple central zero, for all large $X$.
The analytic input on zero locations is the extended Riemann hypothesis for finite-order Hecke characters.

\section{The range at prescribed energies}

A seam between two arithmetic axes has an energy. A circuit of seams has an additional real weight that enters the Euler characteristic in the graph Riemann--Roch formula. He and Jian determined the interval for one circuit and asked which weights can occur together \cite[\S\S8--9]{HJ}. The issue appears already on three paths with common endpoints. If two of the pairwise correlations are one, so is the third. Away from the endpoints the relations depend on which directions can coexist in a single Fourier component.

Let $\Gamma=(V,E)$ be a finite simple graph. Assign energies $e_{ij}\ge0$ to the edges and write $\cC$ for the unoriented simple cycles of length at least three. For $C=(i_1,\ldots,i_k)$ put
\[
 t_C=-b(C)/2,\qquad
 T_C(A)=\rtr\big(A_{i_k i_1}\cdots A_{i_2i_3}A_{i_1i_2}\big).
\]
Here $b(C)$ is the weight of \cite{HJ}. Our convention is that $A_{ij}$ maps the space at $i$ to the space at $j$, and $A_{ji}=A_{ij}^*$. Over the quaternions $\rtr$ is the real part of the sum of the diagonal entries. It is cyclic even for rectangular factors, by $\operatorname{Re}(pq)=\operatorname{Re}(qp)$. Write $\norm A^2=\rtr(A^*A)$. Define
\[
 D_v=\deg(v)+\#\{C\in\cC:v\in C\},\qquad
 r_v=\left\lfloor\frac{1+\sqrt{1+8D_v}}4\right\rfloor .
\]

\begin{theorem}\label{thm:main}
A tuple $(t_C)_{C\in\cC}$ is attainable by arithmetic packets at some finite level with the given energies if and only if there are maps
\begin{equation}\label{eq:test}
 A_{ij}:\HH^{r_i}\longrightarrow\HH^{r_j},
 \qquad A_{ji}=A_{ij}^*,\qquad
 \norm{A_{ij}}^2=e_{ij},\qquad T_C(A)=t_C .
\end{equation}
One finite totally imaginary Galois level, depending only on $\Gamma$, suffices for every such tuple and every choice of energies. The seams may be smooth and effective, with independently prescribed half-lines of support. Adjusted widths can be prescribed separately.
\end{theorem}

Thus the test uses just real polynomial equations of specified sizes. The image is compact at fixed energies and semialgebraic, including its boundary. The theorem applies to tuples of individual cycle weights even when several cycles contribute to the same coefficient of the width polynomial. Section~\ref{sec:fixed} treats a level specified in advance.

The passage to a finite matrix test has two different parts. At a vertex, a simple cycle uses exactly one incoming and one outgoing matrix. This allows a reduction of dimension that preserves all the prescribed numbers at once. In the opposite direction, the formal act of putting matrices in one block has an arithmetic cost. The block must be present, and a zero of order $m$ repeats the same block $m$ times. For example, dividing each edge matrix by $\sqrt m$ restores its energy but multiplies a triangle trace by $m^{-1/2}$.

\begin{theorem}\label{thm:force}
For every $r\ge1$ there is a graph on $8r+4$ vertices with a vertex cover of size four and a tuple with $e_{ij}=1$, $t_C\in\{0,1,-1\}$, realizable in dimension $r$ over $\HH$, with the following property. At a prescribed level the tuple is attainable precisely when some irreducible symplectic Artin representation of that level of complex dimension at least $2r$ has a simple central zero.
\end{theorem}

Here and below symplectic means that the irreducible complex representation admits a nondegenerate invariant alternating form. The theorem explains why the arithmetic input to the converse in Theorem~\ref{thm:main} can be read back from graphs.

\begin{theorem}\label{thm:artin}
For each $d\ge1$ there is a family of irreducible symplectic monomial representations of $\Gal(\overline{\Q}/\Q)$ of degree $4d$, all of root number $-1$, in which the lower limiting proportion with a simple central zero is at least $1/4$. In particular, for some $c_d>0$ and all sufficiently large $X$, at least $c_d X^{1/2}$ inequivalent such representations of conductor at most $X$ have a simple central zero.
\end{theorem}

Section~\ref{sec:count} proves the lower limit along any sequence of admissible relative conductors whose norms tend to infinity. We use the finite-order Hecke case of the extended Riemann hypothesis (ERH) in \cite[Corollary 1.2]{ERH}. The representations in Theorem~\ref{thm:artin} are induced from characters, so the analytic continuation needed for this theorem is classical.

The relevant scale can be seen from two norms. The conductor varies as the fourth power of an ideal norm $P$. A prime power contributing to the average away from conjugation-fixed primes must satisfy a divisibility condition of norm about $P^2$. This excludes those contributions for Fourier support strictly inside $(-1/2,1/2)$. The power four stays fixed as $d$ grows because we vary a character over a field of degree $2d$ and twist a fixed two-dimensional representation over that field. On returning to $\Q$, the sign and the dimension are controlled independently.

\subsection{Relation to earlier work}

The packet and the interpolation theorem come from OpenAI's construction of synthetic arithmetic cohomology \cite{SAC,Art}. For the finite graph formula see Liu and Liu \cite{LL}, He and Jian \cite{HJ} and the work on regular intersections \cite{MTg}. Helminen \cite{Hel} studies cycle traces and the determination of single-cycle defects. We use the normalization, conjugation grouping and single-cycle bound of \cite[\S\S1,6,8]{HJ}. Their scalar construction gives phases at one conjugate pair of simple zeta zeros. We determine the simultaneous range with the full packet space available.

For the arithmetic question, the quaternionic twists of Shankar, Södergren and Templier \cite[\S8]{SST} provide an important two-dimensional comparison. Their Theorem~8.6 gives one-level density with support inside $(-4/11,4/11)$, and they discuss wider support on p.~57. The preprint \cite{MTh} treats simultaneous simple central zeros in Hamiltonian $2$-extensions. Its nonlinear irreducibles have degree two. Here the degree of a single irreducible is unbounded. The family, indexed by relative ray characters at fixed conductor, is different. The density argument below uses character orthogonality and the ideal of a difference $u-1$ in a CM field.

\section{Packets as matrices}\label{sec:packets}

Fix a finite totally imaginary Galois extension $F_0/\Q$ with group $G$. In the construction of \cite{SAC}, a real seam $p_{ij}$ has matrices
\[
 B_{ij}(\pi,\gamma)=\int_{\R\times G}e^{(1/2+i\gamma)t}
      p_{ij}(t,g)\pi(g)^{-1}\,dt\,dg
\]
with probability Haar measure on $G$. The indices are the distinct pairs $u=(\pi,\gamma)$ of an irreducible unitary type and a zero $1/2+i\gamma$ of its completed Artin function. Denote its order by $m_u$. We use the spectral results of \cite{Art,SAC}, in particular holomorphy in the open strip and the real ordinates. The reverse seam has matrix $B_{ij}^*$. By the definitions of the weights,
\begin{equation}\label{eq:normal}
 e_{ij}=\tfrac12\sum_u m_u\norm{B_{ij}(u)}^2,\qquad
 t_C=\tfrac12\sum_u m_u T_C(B(u)).
\end{equation}
These formulas suffice here. When used in the Euler characteristic, a transposition has weight $-e_{ij}$ and a longer unoriented cycle has weight $-2t_C$. Singleton weights are the adjusted widths. They can be reset by changing the unary poles \cite[\S8]{HJ}.

Group the indices into orbits $\omega$ of $(\pi,\gamma)\mapsto(\bar\pi,-\gamma)$. Write $n=\dim_{\C}\pi$ and $m=m_u$ for a member of the orbit. The matrix algebra, its size $l_\omega$ and the repetition count $a_\omega$ are as follows.
\[
\begin{array}{lccc}
\text{orbit}&\kk_\omega&l_\omega&a_\omega\\ \hline
\text{two members}&\C& n & m\\
\text{one member, real type}&\R& n & m/2\\
\text{one member, symplectic type}&\HH& n/2 & m
\end{array}
\]
Indeed, a two-member orbit supplies conjugate matrices in conjugate bases. At a fixed point $\gamma=0$ the matrices commute with the antiunitary structure of the irreducible. For a real type the global sign is $+1$ by Fröhlich--Queyrut \cite{FQ}, so the central order is even. For a symplectic type the antiunitary squares to $-1$. In an orthonormal basis of pairs it gives the ordinary quaternionic model, whose complex trace is twice the real quaternionic trace. This accounts for both factors of $1/2$ in \eqref{eq:normal}. We obtain matrices $M_{ij}^\omega$ over $\kk_\omega$ satisfying
\begin{equation}\label{eq:orbits}
 e_{ij}=\sum_\omega a_\omega\norm{M_{ij}^\omega}^2,\qquad
 t_C=\sum_\omega a_\omega T_C(M^\omega).
\end{equation}
For any cycle of length $k\ge3$, the pointwise bound $\abs{T_C(M)}\le\prod_{ij\in C}\norm{M_{ij}}$ follows by Hilbert--Schmidt Cauchy--Schwarz and submultiplicativity. Applying Hölder on the list with repetitions and using $\ell^2\subset\ell^k$ proves absolute convergence and gives
\begin{equation}\label{eq:bound}
 |t_C|\le\prod_{ij\in C}\sqrt{e_{ij}} .
\end{equation}

\begin{lemma}\label{lem:realize}
At a fixed level, all choices of the matrices in \eqref{eq:orbits} on finitely many orbits, zero elsewhere, occur. The support and effectivity assertions of Theorem~\ref{thm:main} hold.
\end{lemma}
\begin{proof}
We detail the passage from a scalar to a matrix in the argument of \cite[Corollary 13.11]{SAC}. At a chosen ordinate $\gamma$, that proof gives a smooth $h$ of exponential decay with all derivatives whose transform $\int h(t)e^{iyt}\,dt$ is one at $\gamma$ and zero at all other distinct ordinates of the level. At zero we may take $h$ real. For the desired complex matrix $B$ at type $\pi$ form the balanced test
\[
 h(t)\,n\,\tr(B\pi(g)).
\]
By matrix coefficient orthogonality its group Fourier transform with the inverse convention is $h(t)B$ at $\pi$ and zero at inequivalent types. For a two-member orbit add the complex conjugate of the test. This supplies exactly the second entry, including when the two ordinates agree and the types differ. At a fixed point the group factor is real since $B$ and $\pi(g)$ commute with the antiunitary. Use the test once.

Sum on each edge. Apply positive interpolation \cite[Theorem 5.13]{SAC} to the resulting real balanced functions, choosing the support on the required side for each edge. Unbalancing the nonnegative outputs gives effective seams with exactly these packets. Prescribe one orientation per edge and take the reverse by adjunction.
\end{proof}

\subsection{Dimension reduction at a vertex}

Embed $\R,\C$ in $\HH$ and take ordinary block sums with $a_\omega$ identical copies. Norm squares and real traces add. Start with any finite truncation of \eqref{eq:orbits}.

\begin{lemma}\label{lem:rank}
In any finite quaternionic realization one can reduce the dimension at $v$ to at most $r_v$ without changing the data or enlarging the other spaces.
\end{lemma}
\begin{proof}
Let the dimension at $v$ be $l$. Orient the incident edges away from $v$, with matrices $B_j$, and replace $B_j$ by $B_j H^{1/2}$ for one positive semidefinite quaternionic Hermitian $H$ of size $l$. The energy becomes $\rtr(HB_j^*B_j)$. A cycle through $v$ uses it only once and has trace of the form $\rtr(HB_k^*U B_j)$ for an unchanged path product $U$. Thus at most $D_v$ real linear measurements of $H$ must retain their values at the identity.

The real dimension of the Hermitian space is $l+4\binom l2=2l^2-l$. If it exceeds $D_v$, choose a nonzero Hermitian $Z$ killed by all measurements. After changing sign if needed, $\lambda_{\max}(Z)>0$. Then $H=I-Z/\lambda_{\max}(Z)$ works and is singular. Restrict the new vertex space to its image and repeat. The final dimension satisfies $2l^2-l\le D_v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} using Theorem~\ref{thm:artin}]
Apply Lemma~\ref{lem:rank} successively at every vertex and pad by zeros. All finite truncations now have the same sizes, and every squared norm is bounded by its prescribed energy. By compactness there is a convergent subsequence as the truncations exhaust the orbits. Absolute convergence in \eqref{eq:orbits} and continuity of the finite equations give \eqref{eq:test} exactly.

Conversely choose $d$ with $2d\ge\max_v r_v$ and use a representation from Theorem~\ref{thm:artin}. Its simple central zero gives one quaternionic orbit of size $2d$ and repetition count one. Take a finite Galois level through which the representation factors, adjoining an imaginary quadratic field if necessary. Inflation preserves the representation type and the Artin function. Pad \eqref{eq:test} by zeros in this orbit and apply Lemma~\ref{lem:realize}. The choice of level is independent of the matrices.
\end{proof}

\section{The range at a specified Galois level}\label{sec:fixed}

Only finitely many counts of zero orbits at the level will enter. Put
\[
 B=\sum_v D_v,\quad L_*=\max\big(\{1\}\cup\{D_v:v\in V\}\big),\qquad
 M=\max\big(\{1\}\cup\{\#\{C:C\ni e\}:e\in E\}\big)^3 .
\]
For every orbit of \eqref{eq:orbits} with $a_\omega\le M$ record its triple
\[
 (\kk_\omega,\min(l_\omega,L_*),a_\omega).
\]
For each possible triple retain the number of such orbits, capped at $B$. In particular an infinite count is recorded as $B$. An empty graph needs no data.

\begin{theorem}\label{thm:fixed}
Use one matrix system of the indicated algebra and size for each retained occurrence, weighted by its indicated repetition count in \eqref{eq:orbits}. The resulting finite equations give precisely the attainable tuples at the specified level.
\end{theorem}

The counts are arithmetic inputs. The theorem does not assume that the multiplicity distribution for a fixed type is known or give a stopping rule for determining a small count by searching for zeros.

\begin{proof}
We first treat finite truncations. For the orbits with $a_\omega>M$, let $h_e$ be their total energy on edge $e$ and $s_C$ their total trace on a cycle of length $k$. Pull a factor $\sqrt{a_\omega}$ into each matrix on the cycle. As in \eqref{eq:bound},
\[
 |s_C|\le M^{1-k/2}\prod_{e\in C}\sqrt{h_e}.
\]
For every nonzero $s_C$ choose a fresh simple conjugate pair of zeros of the Riemann zeta function. Such pairs exist in unlimited number \cite{CGG} and are available at every level via the trivial type. Put real scalars of absolute value
\[
 \beta_C\sqrt{h_e},\qquad
 \beta_C=\left(\frac{|s_C|}{\prod_{f\in C}\sqrt{h_f}}\right)^{1/k}
\]
on that cycle, choosing one sign for the desired trace, and zero elsewhere. No other simple cycle is contained in this edge set. Since $\beta_C^2\le M^{2/k-1}\le M^{-1/3}$, the spent energy on each edge is at most $h_e$. Restore any residual energy by one further simple pair per edge supported on that edge alone. All orbits now used have repetition count at most $M$.

To bound the number of orbits, fix $v$ and form for every orbit the vector of its contributions to the $D_v$ incident energies and cycle traces through $v$, including its repetition count. By conical Carathéodory the sum is a nonnegative combination of at most $D_v$ of those vectors. Indeed, in a longer positive combination subtract a multiple of a linear dependence until a coefficient vanishes. Implement a coefficient by scaling all matrices incident at $v$ in that orbit by its square root. Put the remaining incident matrices to zero. Every affected trace is quadratic in this scaling, and no other data change. The procedure never makes a zero matrix nonzero. After all vertices have been visited, at most $B$ orbits carry any edge.

Reduce each surviving orbit separately by the argument of Lemma~\ref{lem:rank} over its own algebra. The dimension of the Hermitian space is at least $l$ in every case, so size $L_*$ suffices. All operations within an orbit are identical in its repeated copies. Assign the results to the retained occurrences, padding when necessary. For infinite packets, compactness of the resulting fixed list of bounded matrices gives the same conclusion by truncation. Conversely, each retained occurrence can be assigned to an actual distinct orbit and padded to its true size. Lemma~\ref{lem:realize} finishes the proof.
\end{proof}

\section{Path correlations and detection of a symplectic zero}\label{sec:paths}

Suppose paths $P_i$ of length at least two are internally disjoint between common endpoints $x,y$, and that every edge has positive energy. Normalize each matrix by the square root of the edge energy. For the cycle formed by $P_i,P_j$, write $g_{ij}$ for $t_C$ divided by the product of the square roots of its energies.

\begin{proposition}\label{prop:paths}
For a graph consisting of these paths the exact range over all levels is
\[
       (g_{ij})_{i\ne j}\quad\text{such that the completion }g_{ii}=1
             \text{ is positive semidefinite}.
\]
\end{proposition}
\begin{proof}
The normalized path products $V_i$ from $x$ to $y$ have norm at most one, and $g_{ij}=\rtr(V_i^* V_j)$. Completing their real Gram matrix to unit diagonal adds a nonnegative diagonal. Conversely, realize the completed Gram matrix by real unit vectors $u_i$. Fix a unit vector $e$. Along the path use $ee^*$ up to the last edge and $u_ie^*$ there. The path product is $u_ie^*$. Scale back and use the converse construction of Theorem~\ref{thm:main}.
\end{proof}

For four paths the common off-diagonal value $-1/3$ is attainable. It is impossible using only complex scalars, even in arbitrarily many scalar components. Indeed
\[
 0\le \left\|\sum_i V_i\right\|^2=\sum_i\norm{V_i}^2-4\le0.
\]
Thus every product has norm one. For unit scalar lists an entrywise product of two or more lists has norm one only when all lists are supported in the same single coordinate. Nonzero pairwise inner products make that coordinate common to all four paths. One complex coordinate has real dimension two, whereas this Gram matrix has rank three.

At the other extreme, if each edge belongs to at most one simple cycle, \eqref{eq:bound} is the only condition. In the scalar phase construction of \cite[\S8]{HJ}, set the phase of one edge per cycle independently to obtain the desired cosine. Edges of zero energy can always be removed after setting the affected traces to zero.

\subsection{A graph that measures dimension}

We record the equality case used below. For finite systems write all the matrices as block sums in $\HH$, repeating blocks as in \eqref{eq:orbits}. If $\norm A=\norm B=\norm{BA}=1$, then both matrices have rank one and the image line of $A$ is the initial line of $B$. Indeed equality holds in both estimates using the operator norm on one factor and the Hilbert--Schmidt norm on the other. Hence each operator norm is one, exhausting the squared norm in one singular value. Equality then identifies the intermediate lines. In particular each matrix lives in one orbit with repetition count one. A repeated nonzero block would have rank at least two. The same statement holds for a unit-energy triangle of absolute trace one by Cauchy--Schwarz on the last factor and cyclic permutation. The rank and line conclusions in a single block can be read over its own algebra.

\begin{proof}[Proof of Theorem~\ref{thm:force}]
Take vertices $x,y,a,b$ and $4r$ pairs $z_i,z'_i$. Join $x$ and $y$ by each of the two-edge paths through a $z_i$ or a $z'_i$. Include $xa$ and $az_i$ for every $i$, and $by$ and $z_i b$ for $1\le i\le3$. There are no further edges.

In $\HH^r$ take the real orthonormal basis $u_1,\ldots,u_{4r}$ given, in each coordinate in order, by $1,\mathbf i,\mathbf j,\mathbf k$. Let $e$ be the first coordinate vector and put $P=ee^*$. Assign
\[
\begin{aligned}
 A_{xz_i}=A_{xz'_i}=A_{xa}=A_{az_i}&=P,\\
 A_{z_i y}=A_{z'_i y}&=u_i e^*,\\
 A_{by}&=P,\qquad A_{z_i b}=u_i e^* \quad (i\le3).
\end{aligned}
\]
Use all the traces of this assignment. Each oriented factor is a single matrix unit with coefficient a signed quaternion unit. Consequently every real trace belongs to $\{0,1,-1\}$. This proves sufficiency whenever a simple symplectic orbit of size at least $r$ is available.

For necessity take any realization, finite by Theorem~\ref{thm:fixed}. The triangle $xaz_i$ has trace one, so the matrices from $x$ to all $z_i$ share the initial line of $A_{xa}$ in a single orbit of repetition count one. For each $i$ the cycle through $z_i$ and $z'_i$ has trace one. The two path products have norm at most one and inner product one, so both have norm one. They act in the orbit just identified. Thus the products via the $z_i$ have the form $v_i w^*$ with a single initial unit vector $w$ and unit columns $v_i$ over the orbit algebra $\kk$.

The cycles through $z_i$ and $z_j$ for $i\ne j$ have trace zero. Therefore the $4r$ columns $v_i$ are real orthonormal. The triangles $z_i b y$ for $i=1,2,3$ have trace one and force $v_1,v_2,v_3$ into the same $\kk$-line at $y$, the image of $A_{by}$. This requires $\dim_{\R}\kk\ge3$, so $\kk=\HH$. Now $4l_\omega\ge4r$. By the orbit table this is a symplectic representation of complex dimension at least $2r$ with central order one.
\end{proof}

\section{A family of symplectic representations}\label{sec:family}

We now prove the arithmetic input. Fix $d\ge1$. The fields in this section stay fixed while the conductor of a relative character grows. We use arithmetic Frobenius in the Euler products. Write $\Nm$ for the absolute ideal norm, with the field indicated when needed.

\subsection{A two-dimensional representation}

Let $F=\Q(\sqrt5)$, $\pi_5=\sqrt5$ and $\epsilon=(1+\pi_5)/2$. We use that $F$ has class number one and unit group generated by $-1$ and $\epsilon$. The ideal class bound is $\sqrt5/2<2$. For the unit assertion, a unit with real value strictly between $1$ and $\epsilon$ would have integral trace strictly between $2$ and $\sqrt5$ for norm one or between $0$ and $1$ for norm $-1$.

On $(\cO_F/5)^\times$ take the character
\[
           a+b\pi_5\longmapsto \zeta_5^{\,b/a}\qquad
           (a\in\FF_5^\times,\ b\in\FF_5).
\]
The exponent is additive under multiplication because $\pi_5^2=0$ in this ring. At $11$ take the ratio of the two residues, in the order $\pi_5=4,-4$, and apply the character of $\FF_{11}^\times$ sending its generator $2$ to $\zeta_5^{-1}$. The residues of $\epsilon$ are $8,4$. Thus the local factors cancel on $\epsilon$, and their product is trivial on rational units. They give a ray character $\psi$ of order five, trivial at infinity, of conductor $5\cdot11\cO_F$. Indeed its $5$-part is nontrivial on the first principal units, and both primes over $11$ occur. Conjugation in $F/\Q$ inverts $\psi$. Its restriction to the ideles of $\Q$ is trivial, as is also seen on rational principal ideals prime to $55$.

Let $\chi$ be a quartic Dirichlet character modulo $5$ and put
\begin{equation}\label{eq:sigma}
 \sigma=\chi\otimes\Ind_F^{\Q}\psi
       =\Ind_F^{\Q}\big(\psi\,(\chi\circ N_{F/\Q})\big).
\end{equation}
Here induction is on absolute Galois groups, using class field theory for characters. The two conjugates of $\psi$ are distinct, so $\sigma$ is irreducible. The determinant of $\Ind_F^{\Q}\psi$ is the quadratic character of $F$, by the determinant formula for induction (the permutation sign times the character on transfer). This quadratic character is $\chi^2$. Hence $\det\sigma=1$, making $\sigma$ symplectic. Complex conjugation acts by $-I$ since $\chi$ is odd and $F$ is real. Its conductor is
\[
                    N=5^3\,11^2 .
\]
In fact the norm pullback of $\chi$ is tame at $5$, so the inducing character retains exponent two there. The conductor formula for induction multiplies its norm by $|\Delta_F|=5$.

\subsection{The cyclic CM extension}

Write $d=2^a b$ with $b$ odd. Choose a prime $w$ away from $2,5,11$ satisfying
\[
 w\equiv 1+2^{a+1}\pmod {2^{a+2}},\qquad w\equiv2\pmod5 .
\]
The Chinese remainder theorem and Dirichlet's theorem give this choice. The subfield of $\Q(\zeta_w)$ of degree $2^{a+1}$ is totally imaginary since its fixing subgroup has odd order. Take its compositum $K$ with a real cyclic field of degree $b$ of a different prime conductor away from $2,5,11,w$. For $b>1$ use a prime congruent to $1$ modulo $2b$, and for $b=1$ take $\Q$.

Thus $K/\Q$ is cyclic of degree $2d$. Write $c$ for complex conjugation and $L=K^+$ for the fixed field of $c$. The sign of the regular permutation representation is the unique nontrivial quadratic character $\delta$ of $\Gal(K/\Q)$, the Legendre character modulo $w$. In particular
\begin{equation}\label{eq:minus}
          \delta(N)=(5/w)=(w/5)=-1 .
\end{equation}
The field $M$ cut out by $\sigma$ and the field $K$ are linearly disjoint. Their intersection is unramified at every finite prime by the choice of conductors, so is $\Q$ by the discriminant bound. In particular $\sigma_K$, the restriction of $\sigma$ to $K$, stays irreducible.

\subsection{Characters and conductors}\label{sec:ray}

Let $S$ consist of the rational primes dividing $2N\Delta_K|\mu(K)|$, where $\mu(K)$ is the group of roots of unity. Let $\fa$ be a nonzero integral ideal of $L$ prime to $S$, and write $P=\Nm_L\fa$. Take all finite-order Hecke characters $\xi$ of $K$ trivial on $\A_L^\times$ of conductor dividing $\fa\cO_K$. Denote this group by $X(\fa)$ and the subset of exact conductor $\fa\cO_K$ by $X^*(\fa)$. The relation $\xi^c=\xi^{-1}$ follows by taking norms. The conductor of every member is extended from a divisor of $\fa$, since exponents at the two primes of a split pair coincide and the modulus misses the ramified primes.

\begin{lemma}\label{lem:ray}
Uniformly as $P\to\infty$, for every $\varepsilon>0$,
\[
 P^{1-\varepsilon}\ll_{K,\varepsilon}|X^*(\fa)|
   \le |X(\fa)|\ll_{K,\varepsilon}P^{1+\varepsilon},
 \qquad |X(\fa)[2]|\ll_{K,\varepsilon}P^\varepsilon .
\]
More precisely, set $q=\Nm_L\fp$ and let $\eta(\fp)=1$ for a split prime of $K/L$ and $-1$ for an inert prime. There is a constant $C_K>0$ such that
\begin{equation}\label{eq:exact}
 |X^*(\fa)|=C_K
 \prod_{\fp^t\parallel\fa}
 \begin{cases}
  q-\eta(\fp)-1,&t=1,\\
  q^{t-2}(q-1)(q-\eta(\fp)),&t\ge2
 \end{cases}
 +O_K(1).
\end{equation}
\end{lemma}
\begin{proof}
Let $H=\Cl(K)/\operatorname{im}\Cl(L)$, using ideal extension, and put
\[
\begin{aligned}
 R(\fa)&=(\cO_K/\fa\cO_K)^\times/(\cO_L/\fa)^\times,\\
 U&=\{z\in K^\times:(z)=\mathfrak j\cO_K
       \text{ for a fractional ideal }\mathfrak j\text{ of }L\}/L^\times .
\end{aligned}
\]
The map $z\mapsto z/cz$ identifies $U$ with a subgroup of $\mu(K)$. Indeed the ratio is a unit of absolute value one at every complex embedding, hence a root of unity, and the kernel before quotienting is $L^\times$.

For $\fa\ne(1)$ there is an exact sequence
\begin{equation}\label{eq:ray}
 1\longrightarrow U\longrightarrow R(\fa)
  \longrightarrow X(\fa)^\vee\longrightarrow H\longrightarrow1 .
\end{equation}
To see this, present the relative ray class group $X(\fa)^\vee$ as ideals prime to $\fa\cO_K$ modulo extended ideals prime to the modulus and principal ideals generated by elements congruent to one there. This follows from the idele description by clearing valuations and residues at the modulus by weak approximation in $L$ for the subgroup from $\A_L^\times$. There are no real places of $K$. Forgetting the congruence gives $H$. Its kernel consists of principal classes and is the image of the residue units modulo those of $L$. A principal class maps to the identity exactly when, after division by an element congruent to one, its ideal is extended from $L$. For the resulting map from $U$, first multiply a representative by an element of $L^\times$ to give valuation zero at the modulus. Its residue in $R(\fa)$ is well defined. Trivial residue forces $z/cz\equiv1$ there, hence $z/cz=1$ since the residue characteristics avoid $|\mu(K)|$. This proves exactness.

The split and inert local unit counts give
\[
 |R(\fa)|=\prod_{\fp^t\parallel\fa} q^{t-1}(q-\eta(\fp)).
\]
Thus $|X(\fa)|=C_K|R(\fa)|$ for $\fa\ne(1)$ with $C_K=|H|/|U|$, while $|X((1))|=|H|$. Möbius inversion on ideals of $L$ gives \eqref{eq:exact}, the bounded correction coming from the unit ideal. Each local factor divided by $q^t$ is at least $1-2/q>0$ and at most $1+1/q$. The stated estimates follow by absorbing the finitely many small primes into constants. The local quotient modulo $\fp$ is cyclic, with an odd-order kernel upon reduction from higher powers. Hence it has at most two quadratic characters. From \eqref{eq:ray} the number of characters of order dividing two is at most $|H|2^{\#\{\fp:\fp\mid\fa\}}$, which is $O_{K,\varepsilon}(P^\varepsilon)$.
\end{proof}

\subsection{Induction, irreducibility and the sign}

Call $\fa$ admissible if it is prime to $S$ and has trivial stabilizer under $\Gal(L/\Q)$. For $\xi\in X^*(\fa)$ put
\[
 \tau_\xi=\Ind_K^{\Q}\xi,\qquad
 \rho_\xi=\sigma\otimes\tau_\xi=\Ind_K^{\Q}(\sigma_K\otimes\xi).
\]
These definitions also apply to characters of smaller conductor. We first record a fact independent of irreducibility. By \eqref{eq:sigma}, $\rho_\xi$ is induced from a character of $KF$, the product of the pullbacks of the inducing character in \eqref{eq:sigma} and of $\xi$ by the two norms. The character is nontrivial. At a prime over $11$ the former has nontrivial inertia, unchanged by unramified base extension, and the latter is unramified. Thus $L(s,\rho_\xi)$ is an entire Hecke $L$-function over a fixed field. In particular this holds throughout $X(\fa)$, as needed for inversion.

\begin{proposition}\label{prop:sign}
For admissible $\fa$ and $\xi\in X^*(\fa)$ with $\xi^2\ne1$, the representation $\rho_\xi$ is irreducible symplectic of degree $4d$. Its conductor and sign are
\begin{equation}\label{eq:cond}
 Q_\xi=N^{2d}|\Delta_K|^2 P^4,\qquad W(\rho_\xi)=-1 .
\end{equation}
Two such parameters yield equivalent representations if and only if the characters are conjugate under $\Gal(K/\Q)$. Every such orbit has $2d$ elements.
\end{proposition}
\begin{proof}
The conjugates of $\xi$ have distinct conductors except for the pairs interchanged by $c$. Within a pair the characters are inverses and distinct. The same separation holds after twisting $\sigma_K$. In detail, if $\sigma_K\otimes\xi_1\simeq\sigma_K\otimes\xi_2$, their ratio is a self-twist of $\sigma_K$, so is trivial on the kernel of $\sigma_K$. It comes from a character of $\Gal(MK/K)=\Gal(M/\Q)$. At $5,11$ the ratio is unramified, and the inertia image from $K$ is the full inertia image over $\Q$ since $K$ is unramified there. At all other finite primes $M$ is unramified. Thus the character of $\Gal(M/\Q)$ is unramified at every finite prime and is trivial. Restriction of $\rho_\xi$ to $K$ is therefore a sum of distinct irreducibles permuted transitively. This proves irreducibility and the assertion on equivalence.

The induced representation $\tau_\xi$ is orthogonal. In the induced function model, translation on the argument by a lift of $c$ of order two (complex conjugation) on the subgroup side, followed by complex conjugation of values, defines a commuting antiunitary involution since $\xi^c=\bar\xi$. Hence the alternating form for $\sigma$ tensored with the symmetric form for $\tau_\xi$ gives the required form. The determinant of $\tau_\xi$ is $\delta$, since its transfer factor is the restriction of $\xi$ to $\A_{\Q}^\times$, which is trivial. Its conductor is $|\Delta_K|P^2$ by induction. The finite conductors of $\sigma$ and $\tau_\xi$ are coprime, giving \eqref{eq:cond} for the conductor by the unramified tensor formula.

For clarity, at a finite prime where the representation $V$ may ramify and $U$ is unramified, use the standard additive character of conductor zero. The local root number of $V\otimes U$ is that of $V$ to the power $\dim U$ times $\det U(\Frob)^{a(V)}$ for the Artin exponent $a(V)$, with inverse determinant under the opposite Frobenius convention. This follows by splitting $U$ into unramified characters and using \cite[\S3.4.5]{Tate}. Here the determinants have order at most two. At infinity $\sigma$ is two copies of the sign character and $\tau_\xi$ has $d$ copies each of the trivial and sign characters. The archimedean root factor of the tensor is $(-1)^d$, exactly the product of the factors of $\sigma$ and $\tau_\xi$ raised to powers $2d$ and $2$. Consequently
\[
 W(\rho_\xi)=W(\sigma)^{2d}W(\tau_\xi)^2\,\delta(N)=-1
\]
by self-duality and \eqref{eq:minus}. The functional equation gives odd central order.
\end{proof}

\section{One-level density at each relative conductor}\label{sec:density}

The main point is a restriction on when the character average at a prime power can be nonzero. A prime $\fh$ of $K$ fixed by $c$ will contribute the symmetry term. For all other primes there is an elementary lower bound on the norm of a surviving power.

\begin{lemma}\label{lem:norm}
Let $\fh\ne c\fh$, $j\ge1$, and $\fh\nmid\fb\cO_K$. If
$\sum_{\xi\in X(\fb)}\xi(\fh)^j\ne0$, then
\begin{equation}\label{eq:key}
                  (\Nm_L\fb)^2\le 2^{2d}(\Nm_K\fh)^j .
\end{equation}
\end{lemma}
\begin{proof}
By orthogonality and the relative ray description,
$\fh^j=(\alpha)\mathfrak j\cO_K$ for some fractional ideal $\mathfrak j$ of $L$ and $\alpha\equiv1\bmod\fb\cO_K$. Put $u=\alpha/c\alpha$. Then
\[
 (u)=\fh^j(c\fh)^{-j},\qquad u\ne1,\qquad
 u\equiv1\bmod\fb\cO_K .
\]
All conjugates of $u$ have absolute value one because $K$ is CM. The nonzero integral ideal $(u-1)(c\fh)^j$ is divisible by $\fb\cO_K$. Its norm is at most $2^{2d}(\Nm_K\fh)^j$, giving the assertion.
\end{proof}

Write $\widehat f(y)=\int_{\R} f(x)e^{-2\pi ixy}\,dx$. The zeros in the following sum are the nontrivial zeros, counted with multiplicity.

\begin{theorem}\label{thm:density}
For any real even Schwartz function $f$ with $\supp\widehat f\subset(-1/2,1/2)$, put $R=P^4$. As $P=\Nm_L\fa\to\infty$ through ideals prime to $S$,
\begin{equation}\label{eq:density}
 \frac1{|X^*(\fa)|}\sum_{\xi\in X^*(\fa)}
     \sum_{1/2+i\gamma_\xi} f\left(\frac{\gamma_\xi\log R}{2\pi}\right)
     =\widehat f(0)+\tfrac12 f(0)+o(1).
\end{equation}
Here the inner sum is for $L(s,\rho_\xi)$. For admissible ideals the same conclusion holds with the characters of order dividing two omitted.
\end{theorem}

\begin{proof}
Fix $s_0<1/2$ with $\supp\widehat f\subset[-s_0,s_0]$. Denote the inner sum by $Z_\xi$. We use the explicit formula for a finite-order Hecke $L$-function in the normalization of \cite[Proposition~2.1]{SST}. For emphasis, the prime sum can be written over $K$ using $\sigma_K\otimes\xi$ by the induction identity for Artin $L$-functions. Away from $S\fa$ the coefficient at $\fh^j$ in the negative logarithmic derivative is
\[
  (\log\Nm\fh)\,\tr\sigma_K(\Frob_{\fh}^j)\,\xi(\fh)^j .
\]
For $\xi\in X(\fa)$, including those of smaller conductor, define
\[
 T_\xi=\frac{2}{\log R}
 \sum_{\substack{\fh\nmid S\fa,\ \fh\ne c\fh\\ j\ge1}}
 \frac{\log\Nm\fh}{(\Nm\fh)^{j/2}}\,
 \operatorname{Re}\big(\tr\sigma_K(\Frob_{\fh}^j)\xi(\fh)^j\big)
 \widehat f\left(\frac{j\log\Nm\fh}{\log R}\right).
\]
Here $\fh\nmid S\fa$ abbreviates exclusion of all primes above $S$ and all divisors of $\fa\cO_K$. Let $I_\xi$ be the same expression for $\fh=c\fh$. With $Q_\xi$ the actual conductor, the formula is
\begin{equation}\label{eq:explicit}
 Z_\xi=\frac{\log Q_\xi}{\log R}\widehat f(0)-T_\xi-I_\xi+o(1)
\end{equation}
uniformly. Indeed, the two logarithmic derivatives on moving the contour across the zeros give the factor $2$ and real part. The archimedean term apart from the conductor is $O_f(1/\log R)$ because the field and infinity types are fixed. The terms above $S$ cost $O_{K,f}(1/\log R)$. All other omitted terms cost at most a constant times
\[
 \frac1{\log P}\sum_{\fh\mid\fa\cO_K}\frac{\log\Nm\fh}{\sqrt{\Nm\fh}}=o(1).
\]
To see uniformity, keep primes of norm at most a fixed $Y$ apart and bound the remaining sum before normalization by $2\log P/\sqrt Y$, then let $Y$ tend to infinity. For primitive $\xi$ the conductor in \eqref{eq:cond} applies even without an irreducibility assumption, by the same finite conductor computation. For all $\xi\in X(\fa)$ it gives an upper bound.

\medskip
\noindent\textit{Primes fixed by $c$.}
Outside $S$, these are the primes above inert primes $\fp$ of $L$. They satisfy $\Nm_K\fh=(\Nm_L\fp)^2$ and $\xi(\fh)=1$ away from $\fa$, since the ideal is extended. Powers $j\ge2$ give $O(1/\log R)$ by absolute convergence. In the first power we can restore the primes over $\fa$ with the same $o(1)$ error as above. Thus, writing $q=\Nm_L\fp$,
\begin{equation}\label{eq:inert}
 I_\xi=\frac4{\log R}
 \sum_{\substack{\fp\nmid S\\\fp\ \mathrm{inert\ in}\ K}}
  \frac{\log q}{q}\tr\sigma_L(\Frob_{\fp}^2)
       \widehat f\left(\frac{2\log q}{\log R}\right)+o(1).
\end{equation}
Here $\sigma_L$ denotes restriction, and its trace is real. The Galois group of $MK/L$ is the product of $\Gal(M/\Q)$ and $\Gal(K/L)$. On this product the class function selecting the inert element of the second factor and taking $\tr\sigma(g^2)$ on the first has mean $-1/2$. Indeed the mean of $\tr\sigma(g^2)$ is the Frobenius--Schur indicator $-1$. Equivalently this is the difference of the dimensions of invariants in the symmetric and alternating squares, here $0-1$.

The prime ideal theorem for this fixed extension in Chebotarev form therefore gives the weighted sum of the class function times $\log q$ up to $Y$ as $-Y/2+o(Y)$. Partial summation in \eqref{eq:inert}, with $u=2\log q/\log R$, yields
\[
 I_\xi=-\int_0^\infty\widehat f(u)\,du+o(1)=-\tfrac12 f(0)+o(1).
\]
In particular the sign in \eqref{eq:explicit} makes the contribution to the zero sum positive when $f(0)>0$.

\medskip
\noindent\textit{The other primes.}
We need a uniform bound on $T_\xi$ before averaging over primitive characters. In any interval $[t,t+1]$ the zero count is $O_{K,d}(\log(2P(2+|t|)))$. This standard local bound follows by taking the real part of the logarithmic derivative of the completed Hecke function at $2+it$. The Hadamard product and the functional equation give the sum of the positive kernels
\[
 \frac{2-\operatorname{Re}\rho}{(2-\operatorname{Re}\rho)^2+(t-\operatorname{Im}\rho)^2}
\]
over zeros $\rho$. The Euler product there is absolutely convergent, the gamma derivatives are $O_{K,d}(\log(2+|t|))$, and $\log Q_\xi=O_{K,d}(\log(2P))$. Each zero in the interval contributes a fixed positive lower bound. By ERH the ordinates in $Z_\xi$ are real. Summing the Schwartz bound on unit intervals gives $Z_\xi=O_{K,d,f}(\log(2P))$ and hence the same estimate for $T_\xi$ by \eqref{eq:explicit}.

Crucially, $T_\xi$ uses the same omitted primes and scale for every $\xi\in X(\fa)$. For a divisor $\fb\mid\fa$ with $\Nm_L\fb>2^dP^{2s_0}$, Lemma~\ref{lem:norm} gives
\[
                   \sum_{\xi\in X(\fb)} T_\xi=0 .
\]
Indeed each power in the support has $(\Nm_K\fh)^j\le P^{4s_0}$, too small for \eqref{eq:key}. Inverting on the divisors of $\fa$ now gives
\[
 \left|\sum_{\xi\in X^*(\fa)}T_\xi\right|
 \ll \log(2P)
   \sum_{\substack{\fb\mid\fa\\ \Nm\fb\le2^dP^{2s_0}}}|X(\fb)|
 \ll_{K,d,f,\varepsilon} P^{2s_0+\varepsilon}.
\]
We used Lemma~\ref{lem:ray} and the ideal divisor bound $O_{K,\varepsilon}(P^\varepsilon)$, with smaller exponents before combination. Since $2s_0<1$, division by $|X^*(\fa)|$ gives $o(1)$. This proves \eqref{eq:density}. The bound on $Z_\xi$ and the last assertion of Lemma~\ref{lem:ray} justify discarding the characters of order dividing two.
\end{proof}

\section{Simple central zeros and distinct representations}\label{sec:count}

For each admissible $\fa$ let $\mathcal X_{\fa}=\{\xi\in X^*(\fa):\xi^2\ne1\}$ and $m_\xi=\ord_{s=1/2}L(s,\rho_\xi)$.

\begin{proof}[Proof of Theorem~\ref{thm:artin}]
For a nonnegative $f$ as in Theorem~\ref{thm:density} with $f(0)=1$, ERH gives $m_\xi\le Z_\xi$. We may take $\widehat f(0)$ arbitrarily close to two. Namely, take real, even, smooth functions $g$ supported compactly inside $(-1/4,1/4)$, of integral one, approaching $2\mathbf1_{[-1/4,1/4]}$ in $L^2$. Let $f=|\widehat g|^2$. Then $\widehat f$ has the required support and $\widehat f(0)=\norm g_2^2\to2$. Taking the conductor limit first gives
\[
 \limsup_{\substack{\Nm\fa\to\infty\\\fa\ \mathrm{admissible}}}
 \frac{1}{|\mathcal X_{\fa}|}\sum_{\xi\in\mathcal X_{\fa}}m_\xi
 \le \frac52 .
\]
By Proposition~\ref{prop:sign} all these orders are positive odd integers. If the fraction with $m_\xi=1$ is $p_{\fa}$, the average is at least $3-2p_{\fa}$. Hence
\[
 \liminf_{\substack{\Nm\fa\to\infty\\\fa\ \mathrm{admissible}}}p_{\fa}
 \ge\tfrac14 .
\]

We spell out the conversion to a count by conductor. Among ideals prime to $S$ in $Y\le\Nm\fa<2Y$ there are $\asymp_K Y$ choices by the ideal counting theorem. At most $O_K(Y^{1/2})$ have a nontrivial stabilizer. Indeed an ideal fixed by a nonidentity automorphism of $L$ descends to its fixed field, since its primes are unramified and exponents are constant on each orbit. Norms from such a proper subfield are raised to a power at least two.

There is a positive fraction of these admissible ideals on which $\sum_{\fp\mid\fa}1/\Nm\fp$ stays bounded by a constant depending only on $K$. Its sum over all the ideals in the interval is
\[
 \ll_K Y\sum_{\fp}(\Nm\fp)^{-2}\ll_K Y
\]
by counting multiples. On this fraction the local product in \eqref{eq:exact}, divided by $P$, is bounded below by a positive constant since $q\ge3$ and the factors are at least $1-2/q$. Therefore $|\mathcal X_{\fa}|\gg_K Y$ there. The preceding proportion yields $\gg_K Y^2$ simple parameters. Each isomorphism class accounts for at most $2d$ such parameters by Proposition~\ref{prop:sign}. Taking $2Y=(X/(N^{2d}|\Delta_K|^2))^{1/4}$ proves the count. The union over all admissible ideals up to a norm bound is closed under conjugation, so the same lower limiting proportion holds among distinct representations in this family.
\end{proof}

\medskip
\noindent\textit{Finite examples.}
The accompanying file \texttt{examples.py} enumerates the simple cycles of the graphs of Theorem~\ref{thm:force} for $1\le r\le4$ and checks their traces by signed matrix units. It also checks the residue characters in \eqref{eq:sigma}, the indicator in the binary dihedral image, choices of $w$ for $1\le d\le100$, and instances of \eqref{eq:exact} and \eqref{eq:key} for $K=\Q(\sqrt{-7})$. The density and simplicity statements are proved analytically above.

\section*{Acknowledgment}
I asked Astra, an AI assistant from OpenAI, to study OpenAI's work on arithmetic tensor geometry, synthetic arithmetic cohomology and the arithmetic tensor curve, paying attention to research that builds on these papers. Astra located the question of He and Jian, developed the matrix and arithmetic arguments, carried out the accompanying checks and drafted the manuscript.

\end{document}